\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={The Kubilius model for polynomial values after deleting prime factors},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\cM}{\mathcal M}
\newcommand{\cE}{\mathcal E}
\newcommand{\cI}{\mathcal I}

\newcommand{\cL}{\mathcal L}
\newcommand{\cR}{\mathcal R}
\newcommand{\cV}{\mathcal V}
\newcommand{\cU}{\mathcal U}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\tv}{d_{\mathrm{TV}}}
\newcommand{\rd}{\rho_{\mathrm D}}
\newcommand{\del}{D^-}
\newcommand{\atm}{\mathbf m}

\newcommand{\wh}{\widehat}

\newcommand{\zunit}{\mathrm i}
\newcommand{\eq}[2]{\mathrm e_{#1}\left(#2\right)}
\newcommand{\topr}{P^+}
\newcommand{\lowp}{P^-}
\makeatletter
\renewcommand*\l@section{\vskip3.1pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries The Kubilius model for polynomial values\\[3pt]
after deleting prime factors\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $F$ be an integral polynomial with $s$ distinct irreducible
factors over the rationals, each of degree at least two and
multiplicity one. For a uniform integer $X<n\le2X$ compare the
prime factors of $F(n)$ up to $y=X^{1/u}$ with a model having
the same local densities and independence between primes.
We find the minimum probability that more than $h$ prime factors
must be deleted for the model to contain the rest. It is
asymptotic to the probability that the sum of the points of a
Poisson process of intensity $s\,\dd t/t$ on $(0,1]$ exceeds
$u$ after removal of its $h$ largest points. At $h=0$ the same
equivalent holds for the total variation distance, even when
we retain the roots observed modulo the prime powers.

One coupling attains the asymptotics simultaneously for all
$0\le h\le\theta_F u$, with $\theta_F>0$, as
$u\to\infty$ with $u\le \sqrt{\log X}/(\log\log X)^3$.
For quadratics the range extends slightly beyond $u/4$.
For the full list of prime factors every fixed number of
deletions fails on a positive proportion of the sample in
every coupling. The proof uses a bilinear estimate for
polynomial congruences with an arbitrary weight on each
root of a smooth modulus.
\end{abstract}
\tableofcontents
\clearpage
\section{How many deletions suffice?}\label{sec:sample}

Consider
\[
        268^2+1=5^2\cdot13^2\cdot17 .
\]
A list containing two copies of $5$, one of $13$ and no $17$
misses two factors, or just one if we ignore multiplicities.
Adding any number of other primes to that list will not help.
If we are allowed to delete two factors before asking for a match,
the smallest product we can require the other list to contain is
$5^2\cdot13=325$. A third deletion brings this down to $25$.

For a sample of $200$ integers the two products lie on opposite
sides of the sample size. Why should this matter? For a given
integer the model has probability roughly inverse in the product
of containing a prescribed set of its factors. When even the
smallest required product is large enough, the union over the
whole sample can still have very small probability in the model.
The issue in the other direction is that many integers can require
the same product. We will count those integers and redistribute
small differences in probability by moving along one prime factor
at a time.

\subsect{Two lists}
Fix a nonconstant $F\in\Z[T]$ separable over $\Q$ and
without a linear factor over $\Q$. Let $s$ be the number of
its irreducible factors over $\Q$ up to associates, and
$f=\deg F$. In particular $f\ge 2s$.
Take $n$ uniform on the integers in $(X,2X]$,
$L=\log X$, $\ell=\log L$ and
\begin{equation}\label{eq:range}
              u\to\infty,\qquad
              u\le\sqrt L/\ell^3,\qquad y=X^{1/u}.
\end{equation}
All logarithms are natural. At each prime $p\le y$ take $U_p$
uniform in $\Z_p$ with the $U_p$ independent.
Thus its reductions modulo powers of $p$ are uniform and compatible.
Use the two products
\begin{equation}\label{eq:lists}
      A=\prod_{p\le y}p^{v_p(F(n))},\qquad
      B=\prod_{p\le y}p^{v_p(F(U_p))}
\end{equation}
to encode the observed and model lists. They are finite almost
surely. For $k\ge1$ put
\[
 \rho(k)=\#\{r\bmod k:F(r)\equiv0\bmod k\},\qquad
 g(k)=\rho(k)/k .
\]
For $k$ composed of primes at most $y$, independence gives
$\Prob_*(k\mid B)=g(k)$. A star indicates the model.

A coupling can make the $U_p$ depend on $n$ provided that both
prescribed marginal laws are respected. We ask how many prime
factors must be deleted from $A$ for the remaining product to
divide $B$. The cost with multiplicity and the cost for distinct
primes are respectively
\[
 \del_\Omega=\sum_{p\le y}(v_p(A)-v_p(B))_+,\qquad
 \del_\omega=\sum_{p\le y}\ind_{p\mid A,\,p\nmid B}.
\]
Insertions are free. We can also require the actual roots
to agree. Put
\[
  \wh A=(A,r_A),\quad r_A=n\bmod A,\qquad
  \wh B=(B,r_B),\quad r_B\equiv U_p\bmod p^{v_p(B)}
                                           \quad(p\mid B),
\]
where $r_B$ is taken modulo $B$. For example, after the three
deletions above the required root is $268\equiv18\bmod25$.
A model providing the other root $7\bmod25$ would supply the
two copies of $5$ with the wrong root. The cost for this
stronger requirement is
\begin{equation}\label{eq:rootcost}
   \del_{\rm root}=\Omega\left(\frac{A}{(A,B,r_A-r_B)}\right)
                    \ \ge\ \del_\Omega\ \ge\ \del_\omega ,
\end{equation}
since a retained product must divide both integers and the
two roots must reduce to the same residue modulo that product.

We also consider exact equality. Write
$\cL$ for law and $\tv$ for total variation distance, the supremum
of the absolute difference in probabilities over all events.
On a countable space this is the least probability of disagreement
over couplings, by matching the smaller of the two masses at each
atom.

\subsect{The limiting probabilities}
In decreasing order let $t_1>t_2>\cdots$ be the points of a Poisson
process with intensity $s\,\dd t/t$ on $(0,1]$. Put
\begin{equation}\label{eq:phi}
        \Phi_h(x)=\Prob\Big(\sum_{j>h}t_j>x\Big)
         \quad(h\ge0),\qquad
        c_*=\frac54\log\frac54-\frac14=0.0289294\ldots .
\end{equation}
Here $s$ is fixed by $F$. The sum is finite almost surely since
its expectation before deletions is $s$.

\begin{thm}\label{th:main}
There is a constant $\theta_F>0$ such that in \eqref{eq:range},
uniformly for integers $0\le h\le\theta_F u$, we have
\begin{equation}\label{eq:optimum}
 \inf_{\rm couplings}\Prob(\del_\star>h)\sim\Phi_h(u),
                  \qquad \star\in\{\omega,\Omega,{\rm root}\}.
\end{equation}
For $f=2$ this holds throughout
\begin{equation}\label{eq:hrange}
   0\le h\le\frac u4+(c_*-\eps)\frac u{\log u}
\end{equation}
for any fixed $\eps>0$. Moreover,
\begin{align}
 \tv(\cL(\rad A),\cL(\rad B))
   &\sim \tv(\cL(A),\cL(B))\notag\\
   &\sim \tv(\cL(\wh A),\cL(\wh B))\sim\Phi_0(u),\label{eq:tv}
\end{align}
where $\rad$ is the product of the distinct prime divisors.
One coupling has $\Prob(\wh A\ne\wh B)\sim\Phi_0(u)$ and attains
\eqref{eq:optimum} to relative error $o(1)$ for all three costs
and all the indicated $h$ simultaneously.
\end{thm}

For example $F(n)=(n^2+1)((n+1)^2+1)$ gives $s=2$.
Both factors are evaluated at the same $U_p$ in the model.

Write $\rd$ for the Dickman function, one on $[0,1]$ and given
by $v\rd'(v)=-\rd(v-1)$ for $v>1$. Let $\xi(v)$ be the positive
solution of $\exp(\xi)=1+v\xi$ for $v>1$. For $s=1$ and fixed $h$,
with $\gamma$ Euler's constant, the probabilities satisfy
\begin{equation}\label{eq:fixed}
 \Phi_0(u)=e^{-\gamma}\int_u^\infty\rd(v)\dd v,\qquad
 \Phi_h(u)\sim
 \frac{e^{-\gamma}\rd(u)}{\xi(u)(u\xi(u))^h}.
\end{equation}
Thus one deletion already gains a factor asymptotic to $u\log u$.
For growing $h$ we give a uniform equivalent in
Proposition~\ref{prop:saddle}.

\subsect{All prime factors}
If we instead take all the factors of $F(n)$, a bounded number
of deletions can never suffice with probability tending to one.
The obstruction is local in the sizes of the primes.

\begin{thm}\label{th:band}
Let $\cM$ be any random set of primes satisfying, for all finite
sets $S$ of sufficiently large primes and a fixed $C\ge1$,
\begin{equation}\label{eq:weakmodel}
      \Prob_*(S\subseteq\cM)\le C^{|S|}/\prod_{p\in S}p .
\end{equation}
There are positive constants $c_0,C_1$ such that for every
integer $0\le h\le c_0 L/\ell$ there is an interval
$\cV_h\subset[2,X^{1/(4(h+1))}]$ for which every coupling gives
\[
 \Prob\big(\#\{p\in\cV_h:p\mid F(n),\ p\notin\cM\}>h\big)
           \ \ge\ \exp\{-C_1(h+1)\log(h+2)\}
\]
for large $X$. If $h\to\infty$ and $h=o(L/\ell)$ the lower bound
can be taken to be $\exp\{-(5+o(1))h\log h\}$ when $f=2$.
\end{thm}

The independent model with any upper limit for the primes
satisfies \eqref{eq:weakmodel}, as does the set of primes dividing
a uniform integer from $1$ to any positive integer. No optimality
of the constant $5$ for the full list is asserted.

\Needspace{8\baselineskip}
\section{Earlier comparisons and the product threshold}\label{sec:background}

\subsect{Deletions}
For a uniform integer $N$ between $1$ and $x$, the usual
independent model is $M=\prod_{p\le x}p^{Z_p}$, with independent
$\Prob(Z_p\ge j)=p^{-j}$ for $j\ge0$. Arratia
\cite[Conjecture~1]{Arratia} asked whether one could couple the
two so that $N\mid MP$ always, with $P$ a prime that may depend
on the outcome. His work also treats the minimum expected number
of insertions and deletions. See Haddad and Koukoulopoulos
\cite{HK} for couplings that take into account the sizes of
prime factors. Compare also the construction by a partial
product in random order in Arratia's account.

The present question was prompted by Heilman's preprint
\cite[Theorem~2.1]{Heilman} announcing the one-deletion
coupling. In the description following his theorem he multiplies
the prime factors of $M$ in increasing order for as long as
the product stays at most $x$. We use this same operation on
both lists with a threshold slightly below $X$. We do not
require his theorem. For $n^2+1$ the full product is of order
$X^2$, even though we have only about $X$ choices for $n$.
Products slightly larger than $X$ have a role in both the
obstruction of Theorem~\ref{th:band} and the proof of the
coupling in Theorem~\ref{th:main}.

\subsect{Variation distance}
Comparing a list of valuations with independent variables goes
back to the Kubilius model \cite{Kubilius}. For a uniform
integer see Barban and Vinogradov \cite{BV} and Tenenbaum
\cite[Th\'eor\`eme~1]{Tenenbaum}, the latter giving asymptotics
in parts of the range. Gounder and Schmidt \cite{Gounder}
study limiting distances for selections containing all
primes up to a fixed power of the sample size.
Chen, Jaramillo and Yang \cite{CJY}
treat more general sampling laws. Ford \cite{FordShift}
gives a comparison for shifted primes. Gorodetsky
\cite[Theorem~2.3]{Gorodetsky} obtains a general sieve
bound in terms of errors in divisibility probabilities.
For the present sequence each such error for a modulus $d$
is $O(\rho(d)/X)$. A sum of absolute bounds for the individual
moduli thus gives a level just below $X$.

To find the main term of the distance we will need to pass
beyond $X$. Indeed, consider the small correction to the law at
each observed product $m$ arising from the requirement that
there be no further prime factors up to $y$. Even if $m<X$,
the products tested when sieving the quotient $F(n)/m$ can
exceed $X$. We keep $m$ as a label on one of two factors in
a bilinear estimate for polynomial congruences. This gives
cancellation after putting arbitrary signs on the errors
for the \emph{exact} products and their roots.

In \cite[Proposition~3.1]{Visits} a coupling of lists from
polynomial values controls the total number of edits by an
upper tail of the form $\exp(-c h\log(2+h))$ for a range of
$h$. This uses nested partitions according to the small prime
factors. Here we seek the first-order probability for a given
cutoff and for edits in just one direction, retaining the
individual roots if desired.

\subsect{Two tasks}
Write $R_h(a)$ for the integer obtained by removing the
$h$ largest prime factors, with repetitions, taking $1$ if
$\Omega(a)\le h$. There are two issues with the prediction
that failure should occur at $R_h(A)>X$.

First we need the probability of this event with relative
precision even when it is much smaller than the variation
distance. In \S\S\ref{sec:poisson}--\ref{sec:primeLists} we
evaluate it in a small range around the threshold. For a quadratic, products beyond $X^{5/4}$,
which we bound by counting subproducts, account for the
restriction \eqref{eq:hrange}.

Second, an integer with $R_h(A)\le X$ need not find enough
mass in the model after other integers have been matched.
In \S\S\ref{sec:projection}--\ref{sec:tree} we compare the laws
of the products left after deleting just enough factors to go
below a common threshold. A bound relative to the mass at
each product, with a small exceptional measure, allows us
to match all these requirements at once. The proof of
Theorem~\ref{th:band} in \S\ref{sec:band} can be read separately
after \S\ref{sec:divisibility}.

\subsect{Making use of smoothness}
The analytic input is stated in \S\ref{sec:divisibility}
and proved in \S\S\ref{sec:exchange}--\ref{sec:lifting}.
For a quadratic, \cite[Theorem~2.1]{Sectors} supplies a larger
range, also allowing a root on each side. For $an^2+h_0$ with
$h_0>0$ squarefree and $(a,h_0)=1$, see also Grimmelt and
Merikoski \mbox{\cite[Theorem~1.5]{GQ}} for a smooth test and
a squarefree second factor. In arbitrary degree we use the fact
that all the moduli on one side of our sum are composed of
small primes. We can split such a modulus at prescribed
scales, but an arbitrary weight on a root need not split.
We take a second moment to remove this weight. Then a root
of a larger modulus, divided by the smaller modulus and
rounded down, supplies the translation needed to average
the two tests in the square.

For the resulting sums of roots we adapt the exchange of
auxiliary primes for differences in Xiyu Hu's work on large
prime factors of polynomial values \cite[\S\S3, 5--8]{Hu}.
We allow the auxiliary factors to be composite and the
weights to select roots. At each step we keep the index of
an integer in its progression. A later weight can then read
the factor just removed as a difference of these indices,
even when the step is a nonunit modulo the later factor.

\section{Removing points of the Poisson process}\label{sec:poisson}

Write $S=\sum_jt_j$. The change of variable $r=-\log t$
turns the points into the arrivals of a Poisson process of
rate $s$. After the $h$th arrival, the later points, divided
in the original scale by $t_h$, have the original law and are
independent of the first $h$ arrivals. Hence
\begin{equation}\label{eq:gamma}
       \Phi_h(x)=\E\Phi_0(xe^{G_h}),
\end{equation}
where $G_0=0$ and $G_h$ has density
$s^h r^{h-1}e^{-sr}/(h-1)!$ on $r>0$ for $h\ge1$.

The transform of the sum is $\E e^{bS}=\exp(s I(b))$ at argument $b$, where
\[
            I(b)=\int_0^1\frac{e^{bt}-1}{t}\dd t .
\]
This follows first on a finite interval bounded away from
zero and then by passage to the limit. The transform identity
for the Dickman function \cite[\S1]{Smooth} gives the density
$e^{-\gamma}\rd(x)$ for $s=1$. In general $S$ has density
$g_s$ given by the $s$-fold convolution of this density.
For precise tails of the untrimmed law see also Iksanov
and Iksanov \cite[Theorem~1.2 and \S2]{Iksanov}, taking
their $Q=1$ and $Z_s-1$. We include the calculation for
integer $s$ to keep track of the change when $h$ grows.
For $v>s$ put
\[
             \xi_s(v)=\xi(v/s),\qquad f_s(v)=s I(\xi_s(v))-v\xi_s(v).
\]
We record a uniform version
of the tail calculation since a factor of order $\log u$ in
the exponent matters at the upper end of \eqref{eq:hrange}.

\begin{prop}\label{prop:saddle}
For $x\to\infty$ and integers $0\le h\le x/3$, define
$a\ge0$, $v$ and $q$ by
\[
             v=xe^a,\qquad q=s+v\xi_s(v),\qquad aq=h.
\]
Then uniformly in this range,
\begin{equation}\label{eq:saddle}
      \Phi_h(x)\sim
        \frac{\exp(f_s(v)+a v\xi_s(v))}
        {\xi_s(v)\sqrt{2\pi s I''(\xi_s(v))}}
                         \left(\frac{s}{q}\right)^h .
\end{equation}
For $0\le h\le 3u/10$ and $x=u+O(1/\log^2 u)$ we have
\begin{align}
       \Phi_h(x)&\sim\Phi_h(u),\label{eq:stable}\\
       \log\Phi_h(u)&=-(u+h)(\log u+\log\log u-\log s)+u+o(u).\label{eq:logtail}
\end{align}
For $s=1$ and fixed $h$ one has \eqref{eq:fixed}.
\end{prop}

\begin{proof}
We use the estimate of Alladi \cite[(3.9)]{Alladi}
as quoted in \cite[\S2.2, before (2.12)]{Smooth},
\begin{equation}\label{eq:density}
       e^{-\gamma}\rd(v)=
       \frac{\exp f_1(v)}{\sqrt{2\pi I''(\xi(v))}}\big(1+O(1/v)\big).
\end{equation}
Here $I'(\xi(v))=v$ and
\[
 f_1'(v)=-\xi(v),\qquad f_1''(v)=-1/I''(\xi(v)),\qquad
 I''(\xi(v))\sim v,\qquad \xi(v)=\log v+\log\log v+o(1).
\]
The last two estimates follow directly from the defining
equation.

For fixed $s$ we claim
\begin{equation}\label{eq:dsigma}
          g_s(v)\sim\frac{\exp f_s(v)}
                           {\sqrt{2\pi s I''(\xi_s(v))}} .
\end{equation}
For $s\ge2$ write $b=v/s$ and $W=I''(\xi(b))$.
Extend $f_1$ by zero on $[0,1]$. On $[1,v]$ we have
$f_1''\le-1/v$ since $I''(\xi(t))\le I'(\xi(t))=t$.
Thus for $0\le t\le v$ the tangent at $b$ dominates
$f_1(t)$ by at least $c_s(t-b)^2/v$. For $t<1$ this
follows by using the half of the segment nearest $b$.
In the convolution at $\sum t_i=v$ the linear terms cancel.
The bound $g_1(t)\ll\exp f_1(t)$ shows that the part with
some $|t_i-b|>\sqrt v\log v$ is negligible relative to
the right hand side of \eqref{eq:dsigma}. On the remaining
range the quadratic expansion at $b$ has error $o(1)$ in
the exponent since $f_1'''(t)=O(1/t^2)$ by $I'''\le I''$.
The prefactors in \eqref{eq:density} are uniformly asymptotic
to $(2\pi W)^{-1/2}$. The Gaussian integral over the first
$s-1$ deviations contributes $(2\pi W)^{(s-1)/2}/\sqrt s$,
since the quadratic form has matrix the identity plus the
matrix of ones. This gives \eqref{eq:dsigma}.

For fixed $r\ge0$ the ratio $g_s(v+r/\xi_s(v))/g_s(v)$ tends
to $e^{-r}$. It is $O(e^{-r})$ uniformly for $r\ge0$
by $f_s'=-\xi_s$, concavity and monotonicity of $I''$.
Integration gives $\Phi_0(v)\sim g_s(v)/\xi_s(v)$.

There is a unique $a$ by strict increase of $a q$ from
zero, and $a=O(1/\log x)$.
In \eqref{eq:gamma}, replace $f_s(xe^r)$ in the exponent
by its tangent at $r=a$. This contributes the factor
$\exp(av\xi_s(v))(s/q)^h$ and leaves an expectation under
the gamma distribution of rate $q$ and shape $h$, concentrated
at zero for $h=0$. Its mean is $a$ and its variance $h/q^2$.
The difference of $f_s(xe^r)$ from the tangent is nonpositive
and on $[0,1]$ is $O(x\log x\,(r-a)^2)$ by the derivative
formulas. Thus the difference tends to zero in probability,
since $x\log x\cdot h/q^2=O(1/\log x)$ and the probability
of $r>1$ tends to zero. The ratio of the remaining factors
$1/(\xi_s\sqrt{I''(\xi_s)})$ at $xe^r$ and at $v$ is
bounded for $r\ge0$ and tends to one in probability.
Bounded convergence in this expectation proves
\eqref{eq:saddle}.

Now $s I(\xi_s(u))\sim u$ by l'H\^opital's rule. The tangent at
$a$ evaluated at zero differs from $f_s(x)$ by $O(x/\log x)$,
and $\log q=\log x+\log\log x+o(1)$. This proves
\eqref{eq:logtail}. For \eqref{eq:stable}, restrict
\eqref{eq:gamma} first to $r\le1$. The ratio of the integrands
for $x$ and $u$ tends uniformly to one by \eqref{eq:dsigma}
and $f_s'=-\xi_s$. The remaining integral is at most
$\Phi_0(e\min(x,u))=o(\Phi_h(u))$ by the logarithmic estimate.
For fixed $h$ the tangent error at zero is $o(1)$ and
$q\sim u\xi(u)$. This gives \eqref{eq:fixed} for $s=1$.
\end{proof}

\section{Divisibility by a product of two integers}\label{sec:divisibility}

Write $m\sim M$ for $M<m\le 2M$ and $\tau$ for the divisor
function. Throughout, constants may depend on $F$, fixed
exponents of $\tau$ and fixed constants in the ranges.
We allow a coefficient on $m$ to select a root $r\bmod m$.
For a root of $F$ modulo $md$, use its reduction modulo $m$
in that coefficient. For
$|\alpha(m,r)|\le\tau(m)^C$, $|\beta_d|\le\tau(d)^C$, set
\begin{align*}
 \cE(M,D)&=\sum_{m\sim M,d\sim D}\beta_d
 \bigg(\E\big[\ind_{md\mid F(n)}\alpha(m,n\bmod m)\big]\\
 &\hspace{35mm}
    -\frac1{md}\sum_{\substack{r\bmod md\\md\mid F(r)}}\alpha(m,r\bmod m)\bigg).
\end{align*}
We take $M,D\ge1/2$. For coefficients independent of the root the term subtracted
is $\alpha_m g(md)$. When $md$ has all its prime factors at
most $y$, this subtraction is precisely the model expectation.

Say that a prime is good if it divides neither the leading
coefficient nor the discriminant of $F$. Simple roots lift
uniquely at these primes. In particular $\rho(p^j)=\rho(p)\le f$
for every $j\ge1$ there. At a fixed exceptional prime,
$\rho(p^j)$ eventually stabilizes, possibly at zero. Indeed,
the valuations of $F'$ on sufficiently deep roots are bounded
since $F,F'$ are relatively prime over $\Q$. Hensel's lemma
then puts each such root near a root $r$ in $\Z_p$, where
$v_p(F(n))=v_p(n-r)+v_p(F'(r))$. Thus $\rho(p^j)\ll_F1$
at all primes, and $\rho(m)\ll_F\tau(m)^C$.

\begin{thm}\label{lem:bilinear}
There is a constant $0<\kappa<1/100$ depending only on the
degrees of the irreducible factors of $F$ with the following
property. Suppose $M\le X$, $D\le X^\kappa$,
$\alpha$ is supported on $\topr(m)\le X^\kappa$ and $\beta$
on integers with all prime factors good. Then
\begin{equation}\label{eq:small}
        \cE(M,D)\ll L^{O(1)}\big((M/X)^{1/2}+X^{-\kappa}\big).
\end{equation}
The same bound holds for $\beta(d,n\bmod d)$ on the first
term and $\beta(d,r\bmod d)$ on the second, with
$|\beta(d,t)|\le\tau(d)^C$.
\end{thm}
Here $\topr,\lowp$ are the largest and least prime factors,
with $\topr(1)=1$ and $\lowp(1)=\infty$.
We prove the theorem in
\S\S\ref{sec:exchange}--\ref{sec:lifting}. The coefficient
on a smooth $m$ can be chosen independently for every root
of every such $m$. Neither $(m,d)=1$ nor $MD\ge X$ is
required.

\subsect{Two other estimates}
For $f=2$, changing the sign of $F$ to make its leading
coefficient positive if necessary, \cite[Theorem~2.1]{Sectors}
gives
\begin{equation}\label{eq:bilinear}
        \cE(M,D)\ll L^{O(1)}
            \big((M/X)^{1/2}+(MD^4/X^2)^{1/8}\big)
\end{equation}
when $1\le M,D\le X$, $MD\ge X$ and $MD^4\le X^2$, even
without smoothness or good prime restrictions. The two
coefficients can both depend on the roots as above. We will use
this longer range for the explicit constants in degree two.

For any $F$ a count of individual residue classes gives
\begin{equation}\label{eq:interval}
       \Prob(k\mid F(n))=g(k)+O(\rho(k)/X).
\end{equation}
The same error bound holds with a weight of modulus at most
one on each root on both sides. In summing such bounds we
use $\sum_{j\le V}\tau(j)^C\ll V\log^{O(1)}(2V)$, by the
elementary divisor moments.

\subsect{Separating comparisons}\label{sec:rank}
We will use Theorem~\ref{lem:bilinear} with a bounded number
of inequalities between functions of the two indices.
Rank the two sets of values in one list, with equal ranks
for equal values, and expand the interval test on the rank
difference on a cyclic group of order four times the number
of ranks plus one. The Fourier coefficient at a least
absolute representative $j$ is $O(1/(1+|j|))$ by the geometric
sum. Since all lists have size $X^{O(1)}$, the cost in
the sum of absolute coefficients is $O(L)$ per comparison.
Auxiliary choices on each side are allowed before separation.
One then sums the separated coefficients for that index.
We will have at most a fixed power of its divisor count as
multiplicity, up to factors $L^{O(1)}$.

\section{The probability that the remaining product is large}\label{sec:primeLists}

Take $\kappa$ from Theorem~\ref{lem:bilinear} and put
\[
  \theta_F=\begin{cases}
           1/4& (f=2),\\
           \kappa/4& (f>2).
          \end{cases}
\]
In this and the following sections the range of $h$ is that
of Theorem~\ref{th:main}, including \eqref{eq:hrange} when $f=2$.
Throughout its proof set
\begin{equation}\label{eq:params}
  \eta=\frac1{u\log^2 u},\qquad T=X^{1-\eta},\qquad
  w=u^2\log^3u,\qquad z=X^{1/w}.
\end{equation}
We will use
\[
  \log z\ge \ell^3,\qquad
  \frac{\eta L}{u\log u+\ell}\longrightarrow\infty .
\]
Both hold by \eqref{eq:range}. First keep only distinct
primes in $\cV=(z,y]$. For a subset $V$ of these primes set
\[
       t_p=\log_y p,\qquad \sigma(V)=\sum_{p\in V}t_p,\qquad
       \sigma_h(V)=\sum_{j>h}t_{p_j}
                  \quad (p_1>p_2>\cdots\text{ in }V).
\]
Here $\log_y b=\log b/\log y$ and empty sums are zero.
Use $V_A,V_B$ for the sets observed in $A,B$.

\begin{prop}\label{prop:lists}
For $x=u+O(1/\log^2 u)$ and $h$ in this range,
\begin{equation}\label{eq:listslaw}
     \Prob(\sigma_h(V_A)>x)
       \sim \Prob_*(\sigma_h(V_B)>x)\sim\Phi_h(u)
\end{equation}
uniformly.
\end{prop}

\begin{proof}
We first discard sets with more than $K=\lceil(10 f+20)u\rceil$
primes. Their probabilities in the two laws are
$O(\exp(-3u\log u))$. For the model this follows from
$\sum_{p\in\cV}g(p)=O(\log u)$ by the binomial moment of
order $K$. For the actual list, there are at most $(6f+1)u$
primes above $y^{1/6}$ since $|F(n)|\ll X^f$. If the set
has size greater than $K$, we can choose $r=\lceil4u\rceil$
primes below or at $y^{1/6}$. Their product $d$ is at
most $X^{3/4}$. Summing \eqref{eq:interval} over the choices,
the probability is $\ll(C\log u)^r/r!$.

\subsect{Relative comparison for the model}
The part of the Poisson process below $u/w$ has sum distributed
as $(u/w)S$. The probability that it exceeds $1/\log^2u$ is
$O(\exp(-3u\log u))$, by the exponential moment of $S$ at
$\log u$. The count of points above $u/w$ has mean
$O(\log u)$, so exceeding $K$ costs at most the same.
Split $(u/w,1]$ into intervals $J$ of lengths comparable
to $u^{-6}$. For any fixed $A_1>0$,
\begin{equation}\label{eq:odds}
       \sum_{t_p\in J}\frac{g(p)}{1-g(p)}
                =\int_J\frac{s\,\dd t}{t}+O_{A_1,F}(u^{-A_1}).
\end{equation}
For each irreducible factor take the number field generated
by a root. After scaling the root to an algebraic integer,
Dedekind's theorem \cite[Theorem~1]{Conrad} identifies
the roots at all but finitely many primes with degree-one
prime ideals. Distinct factors have no common roots outside
a finite set of places. By the prime ideal theorem in each
fixed field \cite[Theorem~1.1]{HulseMurty},
\[
           \sum_{p\le v}\rho(p)\log p
             =sv+O_F(v\exp(-c_F\sqrt{\log v})).
\]
The higher degrees cost $O_F(\sqrt v\log v)$ and any real
exceptional zero is fixed below one. Partial summation gives
an error $O_F(\exp(-c\sqrt{\log z}))$ for the sum of
$g(p)$ in \eqref{eq:odds}. The change to odds costs $O(1/z)$ in total.

It follows that the probabilities of observing no primes or
no points agree to a factor $1+o(1)$, by taking logarithms.
For a given vector of counts of total at most $K$, multiply
the probability of no primes by the elementary symmetric sums
of the odds within each interval. For the Poisson process the
corresponding factors are the powers of the means divided by
the factorials. Replacing the sum of the odds by the mean
costs a factor $1+o(1)$ in the entire product by
\eqref{eq:odds}. When drawing independently from the normalized
odds in each interval, the probability of any repeated prime
is $O(K^2u^6/z)$ by the union bound on pairs. Hence the
probabilities of every such vector agree to relative error
$o(1)$ uniformly. This distinction between relative and absolute
error is important since even $1/z$ may exceed $\Phi_h(u)$.

Once the counts are fixed, moving each point within its
interval changes the sum after deletions by $O(Ku^{-6})$.
Adding the small points increases it by at most their sum.
The model assertion follows by \eqref{eq:stable} and
\eqref{eq:logtail}.

\subsect{Bounding the lists of largest total weight}
Let
\[
 J_0=\lceil\log^2u\rceil,\qquad H=10J_0,\qquad
 b_0=1+\theta_F,\qquad R=b_0u-H .
\]
We claim for either list that
\begin{equation}\label{eq:longweight}
   \Prob(\sigma(V)>R)
     \le\exp\{-b_0u(\log u+\log\log u+\log b_0-\log s-1)+o(u)\}.
\end{equation}
Here and below use the probability belonging to the list
in question. If the total exceeds $R$, some subset has weight
in $(R,R+1]$ by adding one prime at a time. For
$\theta=\xi_s(b_0u)$, the sum of $g$ over all such products
is bounded by
\[
      e^{-\theta R}\prod_{p\in\cV}(1+g(p)e^{\theta t_p}).
\]
The sum of $g(p)e^{\theta t_p}$ is at most
$O(\log u)+s I(\theta)+o(1)=b_0u+o(u)$ by
\eqref{eq:odds}, separating the constant term from
$e^{\theta t_p}$. This proves the claimed bound for the model.

For each of those products form $d$ from the largest primes
until reaching weight $\theta_F u-H/3$ for the first time, and put
the remaining factors in $m$. In particular
\[
      \log_y d\le \theta_F u-H/3+1,\qquad \log_y m\le u-2H/3+1 .
\]
The first crossing is checked just on $d$ by removing its
least prime. Along with the weight interval we need
$\topr(m)<\lowp(d)$, with both factors squarefree.
On every pair of dyadic ranges $MD>X$ and $M/X\le X^{-cH/u}$.
For $f=2$ we have also $MD^4/X^2\le X^{-cH/u}$.
For $f>2$, $D\le X^\kappa$ and all the primes used are good
and below $X^\kappa$. Thus \eqref{eq:bilinear} for $f=2$ and
\eqref{eq:small} otherwise give total error $O(L^C X^{-c'H/u})$
in passing to the actual sum, using the separation of
comparisons. This proves \eqref{eq:longweight}.

At $h=\theta_F u$ the exponent in \eqref{eq:longweight}
is smaller than the expression in \eqref{eq:logtail} by
$(b_0\log b_0-b_0+1+o(1))u$. The coefficient is positive.
For $f=2$ it is $c_*+o(1)$, so even at the upper end of
\eqref{eq:hrange} the saving in the exponent is at least
$(\eps+o(1))u$. These lists therefore cost $o(\Phi_h(u))$
throughout our range.
\subsect{Comparing exact lists by divisibility}
It remains to compare the probabilities of observing a set
$V$ with
\begin{equation}\label{eq:criteria}
        |V|\le K,\qquad \sigma_h(V)>x,\qquad \sigma(V)\le R .
\end{equation}
For each such $V$ require that all its primes divide the
value. Exclude all the other primes of $\cV$ by the
Bonferroni inequalities, stopping at $J_0-1$ and $J_0$.
A term of order $j$ tests divisibility by the product of
$V\cup U$, where $U$ is disjoint from $V$ and $|U|=j$.
In the model the difference of the two bounds, relative
to the exact probability at $V$, is at most
\[
             u^C(C\log u)^{J_0}/J_0!=o(1).
\]
Indeed the model probability that all the other primes
are absent is at least $u^{-C}$.

We transfer these bounds after summing over $V$.
The product of $V\cup U$ has weight between $x$ and
$b_0u-H+J_0$. For weight $>u+1$, form $d$ as before
up to the first crossing of $\theta_F u-H/3$, using the ordered
union. The remaining factor $m$ has weight at most
$u-2H/3+J_0$. We still have $MD>X$ and the same savings
as for \eqref{eq:longweight}. For weight at most $u+1$ take
the first crossing of $\kappa u/4$ instead. Now
$D\le X^\kappa$ and $M\le X^{1-\eta}$. Use
\eqref{eq:small} in every degree, including just below
$MD=X$.

To check the coefficients, label the primes on each side
by membership of $V$ or $U$. This costs at most
$\tau(m)\tau(d)$ choices. The ordering $\topr(m)<\lowp(d)$
makes the two sets disjoint once the factors themselves
are squarefree. Counts and total weights require only
comparisons. For the middle test in \eqref{eq:criteria}
fix the number $i$ of members of $V$ in $d$. Delete
the largest $\min(i,h)$ members of $V$ in $d$ and then
the largest $h-\min(i,h)$ in $m$, or all those available.
The remaining weight is now a sum of two functions, one
on each side. Thus all comparisons separate exactly and
the first crossing gives a unique representation.
The dyadic subdivisions, counts and separations cost only
$L^{O(1)}$. The total error is $O(L^C X^{-c\eta})$,
which is $o(\Phi_h(u))$ by \eqref{eq:logtail}. The two
bounds from the model prove \eqref{eq:listslaw}.
\end{proof}

\subsect{Additional copies of primes}
For either product in \eqref{eq:lists}, the probability
that the extra copies at primes in $\cV$ have product
greater than $X^\eta$ is $O(X^{-\eta/3})$. Indeed, if the
exponents are $k_p$, then
$2\lfloor k_p/2\rfloor\ge(k_p-1)_+$. Multiplying successive
prime squares, we find a square divisor $q^2$ in
$(X^\eta,X^\eta y^2]\subset[1,X]$. Summing
$\ll g(q^2)$ over these squares gives the claim by
$\rho(q^2)\ll\tau(q)^C$. We will bound the contribution
from primes up to $z$ in the next section.

\section{The product retained below a threshold}\label{sec:projection}

Use bold letters for products with a specified root. Thus
$\atm=(m,r)$, where $r$ is a root of $F$ modulo $m$ and
$\topr(m)\le y$. Write $\atm\mid\wh A$ if $m\mid A$ and
$r_A\equiv r\bmod m$, and likewise for $\wh B$. In operations
that remove prime factors from a labelled product, reduce
the root to the new modulus. For any product $a$ let $a_0$
be its part supported on primes at most $z$. This gives
$\wh A_0,\wh B_0,\atm_0$ when we keep the root.

For $a_0\le T$ write $\pi(a)$ for the product left on deleting
the largest prime factors in order until the product is at
most $T$. Then $\pi(a)_0=a_0$. For $a_0>T$ leave $\pi(a)$
undefined. We use $\pi$ also on labelled products, and we
use two kinds of mass at each $\atm$ with $m\le T$,
\begin{equation}\label{eq:masses}
  \alpha_0(\atm)=\Prob(\wh A=\atm),\qquad
  \alpha_+(\atm)=\Prob(A>T,\ \pi(\wh A)=\atm).
\end{equation}
Define $\beta_0,\beta_+$ using $\wh B$ instead and put
$\nu(\atm)=\Prob_*(\wh B=\atm)$ for all labelled products.
Undefined projections are omitted. We call the masses
with subscript zero regular.

Here is the estimate needed for the coupling. The roles of
the two bounds on $b$ will be different. The first leaves
enough mass at each product to make small exchanges. The
second ensures that the exchanges themselves will cost less
than the variation distance.

\begin{prop}\label{prop:mass}
There are constants $\lambda,c_1>0$ and nonnegative functions
$b(\atm),e(\atm)$ on labelled products with $m\le T$ such that for $j=0,+$,
\begin{align}
  |\alpha_j(\atm)-\beta_j(\atm)|&\le b(\atm)+e(\atm),\label{eq:massone}\\
  b(\atm)&\le \exp(-\lambda u\log u)\nu(\atm),\label{eq:masstwo}\\
  \sum_{\atm} b(\atm)&\le\exp(-(1+\lambda)u\log u),\label{eq:massthree}\\
  \sum_{\atm} e(\atm)&\ll X^{-c_1\eta}.\label{eq:massfour}
\end{align}
\end{prop}

We first give the elementary sieve estimates for the part
up to $z$. We label all retained products by their actual
prime powers, so a restriction on the quotient at $p$ must
be applied even if the retained product already contains $p$.

\subsect{Excluding small primes from a quotient}
When $m\mid q$, $q_0=m_0$ and $\topr(q)\le y$, write
\[
  G(\atm,q)=\Prob_*(\atm\mid\wh B,\ q\mid B,\ B_0=m_0),
           \qquad G(\atm)=G(\atm,m).
\]
Here the root requirement is imposed only modulo $m$.
We have
\begin{equation}\label{eq:G}
     G(\atm)\le u^C\nu(\atm),\qquad
     G(\atm,mv)\le G(\atm) f^{\Omega(v)}/v
           \quad(z<\lowp(v),\ \topr(v)\le y).
\end{equation}
For $z<p\le y$ the chance of a further factor conditional
on the required copies and root is at most $f/p$ when the
requirement is possible, since lifts of simple roots are
unique. The cost of the first comparison is at most
$\prod_{z<p\le y}(1-f/p)^{-1}\le u^C$ since
$\log y/\log z=u\log^3u$.

We use a block form of the elementary sieve, as in
\cite[\S2]{Visits}. There are upper and lower bounds for
the joint test $\atm\mid\wh A$, $q\mid A$, $A_0=q_0$ of the form
\begin{equation}\label{eq:tiny}
          \sum_{\substack{e\le X^{\eta/10}\\\topr(e)\le z}}
                          \lambda_e^\pm\ind_{qe\mid F(n),\ n\equiv r\bmod m} .
\end{equation}
The coefficients are independent of $q$ and
$|\lambda_e^\pm|\ll L^{O(1)}$. The same bounds hold in the
model using $qe\mid B$ and $r_B\equiv r\bmod m$. There the difference
of their expectations is at most $\exp(-20u\log u)G(\atm,q)$.

To prove this, work on $q\mid A$, $\atm\mid\wh A$. For a fixed finite set
of small primes including all exceptional places use exact
inclusion-exclusion to forbid further factors. Divide the
remaining primes up to $z$ into blocks
$z^{2^{-i-1}}<p\le z^{2^{-i}}$, $i\ge0$. If $K_i$ counts
the distinct primes of the block dividing $A/q$, put
\[
       b_i=\lceil20u\rceil+i,\qquad
       U_i=\sum_{j=0}^{2b_i}(-1)^j\binom{K_i}{j},\qquad
       V_i=\binom{K_i}{2b_i+1}.
\]
Bonferroni and telescoping give
\[
   0\le\prod_i U_i-\ind_{\forall i,\ K_i=0}
             \le\sum_i V_i\prod_{j\ne i}U_j .
\]
Use only nonempty blocks. Conditional on $q\mid B$, $\atm\mid\wh B$ in the
model, the mean count in each block is bounded, its probability
of being empty is bounded below, and the mean of $V_i$ is
at most $C^{2b_i+1}/(2b_i+1)!$. Independence of the blocks
gives the claimed relative error by summing these factorial
bounds. Impossible conditions at the fixed primes are
excluded exactly. In the expansion,
\[
           \log e\le O_F(1)+\log z
                  \sum_{i\ge0}(2b_i+1)2^{-i}
                  \ll u\log z=o(\eta L).
\]
A squarefree $e$ specifies its selected primes and there are
$O(1+\ell)$ choices of the distinguished block. This proves
\eqref{eq:tiny}.
\begin{lem}\label{lem:smallpart}
One has
\begin{align}
  \sum_{\atm}|\Prob(\wh A_0=\atm)-\Prob_*(\wh B_0=\atm)|
       &\ll \exp(-15u\log u)+X^{-1/2},\label{eq:tinyTV}\\
  \Prob(A_0>X^\eta)+\Prob_*(B_0>X^\eta)
       &\ll\exp(-10u\log u).\label{eq:tinyTail}
\end{align}
Consequently, for the parameters of Proposition~\ref{prop:lists},
\begin{equation}\label{eq:rest}
     \Prob(R_h(A)>y^x)\sim\Prob_*(R_h(B)>y^x)\sim\Phi_h(u).
\end{equation}
\end{lem}

\begin{proof}
Sum \eqref{eq:tiny} with $q=m\le X^{1/4}$, $\topr(m)\le z$,
over all labels $r\bmod m$.
Using \eqref{eq:interval}, the total absolute cost of
transferring the two expansions is $O(X^{-1/2})$ by the
divisor moments, since $me\le X^{1/4+\eta/10}$. Indeed each root modulo $me$
reduces to just one label at $m$. The relative
sieve error in the model sums to at most $\exp(-20u\log u)$.
For $t=\log u/\log z=o(1)$ we have
\[
        \log\E_* B_0^t
         \ll 1+\sum_{p\le z}(p^t-1)/p\ll u .
\]
Indeed $\rho(p^j)\ll_F1$, the terms of order at least two
are summable, and convexity gives
$p^t-1\le(u-1)\log p/\log z$. The model probability above
$X^{1/4}$ is therefore negligible and the actual one is
bounded by taking complements. This proves \eqref{eq:tinyTV}.
Since $\eta w=u\log u$, the same moment proves
\eqref{eq:tinyTail} first for $B_0$ and then for $A_0$.

Adding factors increases the weight after deletions by at most
the total weight added. Outside the exceptional sets just
estimated and those for additional copies at the end of
\S\ref{sec:primeLists}, the increase from $\sigma_h$ is at
most $2\eta u=2/\log^2 u$. Now apply Proposition~\ref{prop:lists}
at both ends of this interval.
\end{proof}

\section{Comparing masses at each retained product}\label{sec:mass}

\begin{proof}[Proof of Proposition~\ref{prop:mass}]
We compare sums over an arbitrary set of labelled products
$\atm=(m,r)$ with $m\le T$. All the tests at $m$ in what follows
include the condition $n\equiv r\bmod m$, or its counterpart
$r_B\equiv r\bmod m$ in the model when $m\mid B$. For the masses with subscript
$+$ write $A=md$. The product removed is characterized by
\begin{equation}\label{eq:deleted}
  d>1,\quad z<\lowp(d),\quad \topr(d)\le y,\quad
  \lowp(d)\ge\topr(m),\quad m\lowp(d)>T .
\end{equation}
Indeed, restoring just the smallest deleted factor must cross
the threshold. Equality between the two primes in the fourth
test does not multiply the number of choices. For the regular
masses put $d=1$ without imposing \eqref{eq:deleted}.
The same descriptions apply with $A$ replaced by $B$.

\subsect{Two stopping rules}
Set $a_*=\kappa/10$ with $\kappa$ from Theorem~\ref{lem:bilinear}. If $d>X^{a_*}$,
then $m>T/y$ and $d$ has a divisor $d'$ in
$(X^{a_*},X^{a_*}y]$. Bound this part by the sum of
the tests $md'\mid A$, $A_0=m_0$, over all such products
$d'$ of primes in $\cV$.

For $d\le X^{a_*}$ we must have $md\mid A$, $A_0=m_0$,
and no primes from $\cV$ in $A/(md)$. Expand this last
exclusion by Buchstab's identity, stopping a branch as
soon as the product $v$ of selected primes gives
\begin{equation}\label{eq:stop}
                         mv>X^{1+a_*}.
\end{equation}
Explicitly, the indicator of no primes from a set dividing
the quotient equals one minus the sum over its primes $p$
of the test for $p$ dividing it and no smaller prime from
the set dividing it. Iterate on those smaller primes. Thus
each squarefree $v$ enters in decreasing order, just once.
The interior terms give the sum
\begin{equation}\label{eq:interior}
        \sum_{\substack{mv\le X^{1+a_*}\\p\mid v\ \Rightarrow\ p\in\cV}}
           \mu(v)\ind_{mdv\mid A,\ A_0=m_0,\ \atm\mid\wh A}.
\end{equation}
The absolute remainder is at most the sum of the same
indicators with $X^{1+a_*}<mv\le X^{1+a_*}y$ and $v$
squarefree, on dropping the test of first crossing and the
remaining exclusions. No coprimality with $md$ is required.
For example, excluding $p$ from the quotient when $p\mid md$
must test one more copy of $p$ in the value.

\subsect{The errors that use cancellation}
Apply \eqref{eq:tiny} to impose the exact part at most $z$.
For the signed interior terms use the upper polynomial as
an approximation, bounding its error in absolute value by
the difference of the two polynomials. For the positive
remainder bounds use just the upper polynomial.
We claim that the resulting sums of divisibility tests,
including these bounds for the errors, transfer to the model
with an additive error $O(X^{-c_1\eta})$, uniformly over
the original set of $m$.

For $m\ge X^{1-a_*}$ take $me$ on the first side of
Theorem~\ref{lem:bilinear} and $dv$ on the second, or $d'$
in the large $d$ bound. The second variable is at most
$X^{3a_*+o(1)}<X^\kappa$ and supported on good primes.
The first is at most $X^{1-9\eta/10}$ and composed of
primes at most $y\le X^\kappa$ for $u$ large. Each root
on $me$ reduces to a unique label modulo $m$. Every comparison
in \eqref{eq:deleted} and those involving $mv$ separate as
in \S\ref{sec:divisibility}. The factors of the indices give
at most a fixed power of their divisor counts as multiplicity.

For $m<X^{1-a_*}$ necessarily $d=1$, since $T/y>X^{1-a_*}$
for large enough $u$. If $mv<X^{1-a_*}$, sum the
elementary error \eqref{eq:interval} on products
$mve\le X^{1-a_*/2}$ with multiplicity at most
$L^C\tau(mve)^C$. Otherwise write $v=v_1v_2$, where $v_1$
is the shortest initial segment of the decreasing primes
in $v$ giving
\[
          X^{1-a_*}\le mv_1\le X^{1-a_*}y,\qquad
                      mv_1/\lowp(v_1)<X^{1-a_*}.
\]
Put $mv_1e$ on the first side and $v_2$ on the second,
requiring $\lowp(v_1)>\topr(v_2)$. The crossing test is local
to the first side. The product $mv_1e$ is at most
$X^{1-a_*}yX^{\eta/10}\le X^{1-9\eta/10}$.
All the size conditions just used hold again. In particular
the arbitrary restriction on $\atm$ stays on the first side,
even when we move part of the sieve product there. Keeping
$e$ on this side also avoids requiring simple roots at small
primes. The powers of $L$ from summing over dyades and imposing
comparisons are absorbed in $X^{-c_1\eta}$ by reducing $c_1$.
\subsect{The errors that use positivity}
In the model we can sum the bounds for the remainders without
cancellation. With $t=(\log u-2\log\log u)/\log y$ we have
\begin{equation}\label{eq:moments}
       \sum_{\atm} \nu(\atm)m^t\le e^{O(u)},\qquad
       \sum_{v:\ p\mid v\ \Rightarrow\ p\in\cV}
                        f^{\Omega(v)}v^{t-1}\le e^{O(u)} .
\end{equation}
The first bound follows from the moment calculation of
Lemma~\ref{lem:smallpart} with $y$ in place of $z$.
For the second use the Euler product and
$\sum_{p\in\cV}1/p=O(\log u)$, $p^t\le u/\log^2 u$.
At $t=0$ the second sum is $u^{O(1)}$.

For the large $d$ bound, \eqref{eq:G} and \eqref{eq:moments}
give at most
\begin{equation}\label{eq:costd}
            \ind_{m>T/y}\nu(\atm)\exp(O(u))X^{-a_*t}
\end{equation}
at $\atm$, since $d'>X^{a_*}$.
For the stopping error \eqref{eq:stop}, use the moment
on $v$ and the untilted sum on $d$ to get at most
\begin{equation}\label{eq:costv}
              \nu(\atm)\exp(O(u))(m/X^{1+a_*})^t .
\end{equation}
In both estimates we have included the upper polynomial
from \eqref{eq:tiny}, whose model expectation differs from
the exact one by a negligible relative amount. For the
interior terms the model error in the small prime exclusion
is bounded, even after summing absolutely over $d,v$, by
$u^{O(1)}e^{-20u\log u}\nu(\atm)$, by the untilted bound
and \eqref{eq:G}.

Each of \eqref{eq:costd} and \eqref{eq:costv} is at most
$\nu(\atm)\exp(-(a_*+o(1))u\log u)$.
For \eqref{eq:costd} use
$\sum_{\atm:\,m>T/y}\nu(\atm)\le e^{O(u)}(T/y)^{-t}$, and for
\eqref{eq:costv} sum using the first bound of
\eqref{eq:moments}. Both totals are at most
$\exp(-(1+a_*+o(1))u\log u)$. Thus the sum $b(\atm)$
of the model bounds with a sufficiently large constant
factor satisfies \eqref{eq:masstwo} and \eqref{eq:massthree}
for some $\lambda>0$.

For any set $\cU$ of retained labelled products the transfers
now give
\[
  \abs{\sum_{\atm\in\cU}(\alpha_j(\atm)-\beta_j(\atm))}
          \le\sum_{\atm\in\cU}b(\atm)+O(X^{-c_1\eta}),\qquad j=0,+ .
\]
Apply this first where $\alpha_j-\beta_j>b$ and then where
$\beta_j-\alpha_j>b$. Adding the positive excesses, also
over $j$, gives a function $e$ as in \eqref{eq:massone}
and \eqref{eq:massfour}.
\end{proof}

\section{Matching by moving one prime at a time}\label{sec:tree}

A direct match at each retained product might leave an
exceptional mass of order $\sum b(\atm)$. We can afford this
for agreement of the exact lists. It is too large for the
last probabilities in \eqref{eq:optimum}. We will pay for
most of this mass by one deletion among the regular lists.

\subsect{A three-vertex example}
Consider just three products $1,p,p^2$ with compatible roots,
where $z<p\le y$ and $p^2\le T$. Suppose for illustration
that the regular masses in the two laws, in units of $1/6$,
are $(1,3,2)$ and $(2,3,1)$. Matching all common mass first
forces the remaining unit at $p^2$ to go to $1$, at a cost
of two deletions. The following joint law uses the middle
vertex in two different pairs instead.
\[
\begin{array}{c|ccc|c}
       &1&p&p^2&\text{first law}\\ \hline
   1   &1&0&0&1\\
   p   &1&2&0&3\\
   p^2 &0&1&1&2\\ \hline
 \text{second law}&2&3&1&6
\end{array}
\]
Every pair now needs at most one deletion. The price is one
more unit of disagreement. In the proof we must check that
the intermediate vertices have enough regular mass and that
the added probability of disagreement is $o(\Phi_0(u))$.

\begin{proof}[Proof of Theorem~\ref{th:main}]
We first prove the lower bound. Restrict to integers whose
set $V_A$ has size at most $K=\lceil(10 f+20)u\rceil$ and satisfies
$\sigma_h(V_A)>u(1+\eta)$. By Proposition~\ref{prop:lists}
and the estimate for long lists, the probability of this
event is asymptotic to $\Phi_h(u)$. For any one of these
integers, to have $\del_\omega\le h$ the model must contain
one of at most $2^K$ subsets of $V_A$ left after at most
$h$ deletions. Each has product greater than $X^{1+\eta}$
and hence model probability at most $f^K X^{-1-\eta}$.
Take the union in the model over these subsets for \emph{all}
the integers in the sample. This bounds the probability of
success on our event in every coupling by
$O((2f)^K X^{-\eta})=o(\Phi_h(u))$. We used only the marginal
law of the model, with no conditioning on $n$.
This proves the required lower bound already for distinct
primes. For $h=0$ it also gives the lower bound on variation
distance since every coupling of the radicals can be lifted
by conditional sampling.

\subsect{Moving mass on a tree}
For each fixed labelled part $\atm_0$ up to $z$ with
$m_0\le T$, take all labelled products $\atm=(m,r)$
with that part, $m\le T$ and $\topr(m)\le y$.
Connect each vertex with $m\ne m_0$ to its parent
$(m/p,r\bmod (m/p))$ for $p=\topr(m)$.
This gives a tree rooted at $\atm_0$ with depth at most $w$.
For the set $H(\atm)$ of descendants, including $\atm$, we have
\begin{equation}\label{eq:desc}
          \sum_{\mathbf v\in H(\atm)}\nu(\mathbf v)
                 \le G(\atm)\le u^C\nu(\atm)
\end{equation}
by \eqref{eq:G}. The descendants all have the same part up to
$z$, are multiples of $m$ and retain the root modulo $m$.

Use the masses in \eqref{eq:masses} and put
$\alpha=\alpha_0+\alpha_+$, $\beta=\beta_0+\beta_+$.
The signed amount to send from $\atm$ to its parent is
\begin{equation}\label{eq:flow}
                 \sum_{\mathbf v\in H(\atm)}(\alpha(\mathbf v)-\beta(\mathbf v)).
\end{equation}
A negative sign indicates the reverse direction.
At every vertex except a root, the net outgoing amount
is $\alpha(\atm)-\beta(\atm)$ by partitioning the subtree.
The sum of absolute discrepancies from this identity at
the roots is bounded by the left side of \eqref{eq:tinyTV}.
Indeed, the sum of $\alpha-\beta$ over a tree is
$\Prob(\wh A_0=\atm_0)-\Prob_*(\wh B_0=\atm_0)$, since the
projection preserves this part including its root.

The total incident amount at each $\atm$ is at most
\begin{align}
 2\sum_{\mathbf v\in H(\atm)}|\alpha(\mathbf v)-\beta(\mathbf v)|
 &\le4 u^C e^{-\lambda u\log u}\nu(\atm)
                           +4\sum_{\mathbf v\in H(\atm)}e(\mathbf v),\label{eq:cap}
\end{align}
by Proposition~\ref{prop:mass} and \eqref{eq:desc}.
Use only regular mass for these exchanges. Let $O_i,I_i$
be the proposed outgoing and incoming amounts at a vertex $i$.
Multiply the amount on a directed edge $i\to j$ by
\[
             \min\{1,\alpha_0(i)/O_i,\beta_0(j)/I_j\},
\]
using one at a zero denominator. This respects both
capacities. The total reduction is at most
$\sum_i ((O_i-\alpha_0(i))_++(I_i-\beta_0(i))_+)$,
by adding the losses from each of the two ratios separately.
Since $\beta_0(i)=\nu(i)$ and
$\alpha_0(i)\ge \nu(i)-b(i)-e(i)$, for large $u$
\eqref{eq:cap} bounds the summand by
$9\sum_{\mathbf v\in H(i)}e(\mathbf v)$.
Each $\mathbf v$ occurs at most $1+w$ times, so all
reductions together cost $O((1+w)\sum_{\atm} e(\atm))$.
A reduction changes two vertex balances by its magnitude.

\subsect{Forming the joint law}
Each remaining directed amount matches regular mass at
the starting vertex to regular mass at the ending vertex.
These are direct pairings. No realization is moved along
two consecutive edges. At each vertex match as much of the
remaining regular mass on the two sides as possible, then
match as much as possible of the remaining masses of either
kind there. By the balance computation the total mass left
unmatched is at most
\[
  O\big(e^{-10u\log u}+(1+w)X^{-c_1\eta}\big)
\]
including undefined projections, by \eqref{eq:tinyTV}
and \eqref{eq:tinyTail}, reducing $c_1$ if necessary.
Pair the two remainders arbitrarily. All pairings can
be made by sampling conditionally on the required events
in each marginal law.

Along an edge at most one deletion suffices. At the same
vertex, we have $\pi(\wh A)\mid\wh B$, including the root.
If $R_h(A)\le T$ and $A_0\le T$, at most $h$ deletions
suffice for such a match. Thus for $h\ge1$ this coupling gives
\[
      \Prob(\del_{\rm root}>h)\le\Prob(R_h(A)>T)+o(\Phi_h(u))
                               \sim\Phi_h(u)
\]
by \eqref{eq:rest}. Finally, the total amount paired along
edges is at most
\[
   w\sum_{\atm} |\alpha(\atm)-\beta(\atm)|
                         \le 2w\sum_{\atm}(b(\atm)+e(\atm)).
\]
The regular mass of the actual list that misses an identical
regular match is bounded by twice this quantity plus
$\sum_{\atm}|\alpha_0(\atm)-\beta_0(\atm)|$. By \eqref{eq:massthree},
\eqref{eq:massfour} and \eqref{eq:logtail} the result is
$o(\Phi_0(u))$. Adding $\Prob(A>T)\sim\Phi_0(u)$ proves
the upper bound for exact agreement, hence also the remaining
claims of \eqref{eq:optimum} and \eqref{eq:tv}.
\end{proof}

\section{An obstruction in one interval of primes}\label{sec:band}

\begin{proof}[Proof of Theorem~\ref{th:band}]
We no longer assume \eqref{eq:range}. Take $b=4$ when $f=2$
and a fixed integer $b>2/\kappa$ otherwise. We want
$(b+1)j$ prime divisors of comparable size. The product
of $bj$ of them should be just below $X$ and that of any
$(b+1)j-h$ of them should be above $X$. We will count the
extra $j$ factors by a bilinear estimate.

Put $H=h+2$ and define
\begin{align*}
 \omega_*&=\frac{1}{1000b+\log H}+\frac{10^4 b H\log H}{L},
      & j&=\lceil(1+20b\omega_*)(h+1)\rceil,\\
 v&=\frac{1-4\omega_*}{bj},& w_1&=(1-\omega_*)v .
\end{align*}
Take $c_0=10^{-8}/b^2$, so $0<b\omega_*\le0.002$ for
large $X$. Set $\cV_h=(X^{w_1},X^v]$ and $k=(b+1)j$.
The three relevant inequalities are
\[
    bjv=1-4\omega_*,\qquad (b+4)jv\le2-8\omega_*,
            \qquad (k-h)w_1>1+14\omega_* .
\]
For the last use
$(1+20\omega_* /(1+20b\omega_*))(1-5\omega_*)$
as a lower bound.

Split the interval at $X^{(w_1+v)/2}$. In each part
$\sum_p g(p)\gg_F\omega_*$ by the prime ideal theorem
and partial summation as in \eqref{eq:odds}, since
$1/(w_1 L)=o(\omega_*)$. Also $kX^{-w_1}=o(\omega_*)$
uniformly by the choice of $c_0$. Form $m$ from $bj$
distinct primes in the first part and $d$ from $j$ distinct
primes in the second. Choosing one prime at a time leaves
at least $c_2\omega_*$ of available mass at each step.
It follows that
\[
        \sum_{m,d} g(md)\ge
                   B_1:=\frac{(c_2\omega_*)^k}{(bj)!\,j!}.
\]
On each pair of dyadic ranges $MD\ge X^{kw_1}/4>X$,
$M\le X^{1-4\omega_*}$ and $MD^4\le X^{2-8\omega_*}$.
Use \eqref{eq:bilinear} if $f=2$. Otherwise $D\le X^{1/b}$,
all primes involved are good and below $X^{1/b}$, and
we use \eqref{eq:small} with $\omega_*<\kappa$.
In both cases the total discrepancy is
$O(L^{O(1)}X^{-\omega_*})=o(B_1)$. Indeed
$\log(1/B_1)\le k(\log k+\log(1/\omega_*)+O_F(1))$,
$\omega_* L\ge10^4 bH\log H$, and
$\omega_* L/\ell\to\infty$ uniformly. For bounded $h$
use the positive lower bound for $\omega_*$.

A value $|F(n)|\ll X^f$ has at most $2fbj$ prime factors in
$\cV_h$ for large $X$, hence occurs in at most $2^{2fbj}$
pairs. The event of having $k$ or more distinct prime
divisors there has probability at least $2^{-2fbj-1}B_1$.
For each such $n$, fix a list of $k$ of them.
As in \S\ref{sec:tree}, take a union over all these integers
in the model. The probability of covering some list except
for at most $h$ primes is by \eqref{eq:weakmodel} at most
\[
        O\big(X(2C)^k X^{-(k-h)w_1}\big)
           \ll (2C)^k X^{-14\omega_*}=o(2^{-2fbj}B_1).
\]
Subtracting proves the lower bound. If $h\to\infty$
and $h=o(L/\ell)$ then $j/h\to1$ and
$\log(1/\omega_*)=O(\log\log h)$, giving the last assertion.
\end{proof}

In degree two, when $h\to\infty$ with $h\le L/\ell^2$, the
last proof gives the lower bound
$\exp\{-5h(\log h+\log\log h+O(1))\}$ since
$j=h+O(h/\log h)$. The factor count here places no restriction
on the parity of the number of unobserved prime factors.

\section{Exchanging integer factors for differences}\label{sec:exchange}

The rest of the paper proves Theorem~\ref{lem:bilinear}.
In this and the next section $d\ge2$ will be the degree
of one irreducible factor and $D=d(d-1)/2$.
Use $\eq{q}{x}=\exp(2\pi \zunit x/q)$ for integers $q\ne0$
and $x$. A fraction inside this character uses the modular
inverse of its denominator, a unit modulo $|q|$.
A character of modulus $1$ or $-1$ is one.

We need a variant of the exponential sum in Hu
\cite[\S\S6--8]{Hu}. An auxiliary factor occurs both in
the denominator of the phase and as the period of a weight.
Differencing two arguments in the same class removes the
weight, and the difference contains the factor needed to
cancel its occurrence in the denominator. The new point here
is to retain the indices in progressions throughout. This
allows arbitrary integers as the auxiliary factors without
requiring an inverse of a progression step modulo a later
factor.

\subsect{Terminal sums}
We use the following form of Bourgain's theorem, as in
Bourgain and Garaev \cite[Lemma~1]{BG}. For any $\delta>0$
there exist $r_*\ge1$, $\eps_*>0$ and $\tau_*>0$ such
that for any modulus $q'$ and sets $E_i\subset\Z/q'\Z$
with
\begin{equation}\label{eq:bg}
 |E_i|>(q')^\delta,\qquad
 \max_{z\bmod v}|\{x\in E_i:x\equiv z\bmod v\}|
        < v^{-\delta}|E_i|
       \quad(v\mid q',\ v>(q')^{\eps_*}),
\end{equation}
and any $\lambda$ coprime to $q'$,
\[
 \left|\sum_{x_i\in E_i,\ 1\le i\le r_*}
            \eq{q'}{\lambda x_1\cdots x_{r_*}}\right|
                 \ll (q')^{-\tau_*}\prod_i |E_i| .
\]
We may decrease $\eps_*$ to be less than $1/2$.

\begin{lem}\label{lem:end}
There exist $k_0\ge2$ and $\zeta>0$ depending only on $D$
such that for each fixed $k\ge k_0$ the following holds.
Let $H^{1/2}\le q'\le H^{D+1}$, $(\lambda,q')=1$, and let
$b$ be an arbitrary residue. For weights of modulus at most
one supported on $|x|\le C H$ with $(x-b,q')=1$,
\[
   \left|\sum_{x_0,\ldots,x_k}\prod_{i=0}^k w_i(x_i)
             \eq{q'}{\frac{\lambda}{\prod_{i=0}^k(x_i-b)}}\right|
                       \ll H^{k+1-\zeta}.
\]
\end{lem}

\begin{proof}
Use $\delta=1/(8(D+1))$ in \eqref{eq:bg}, and take
$k_0=\max(2,r_*)$. Fix the extra variables, absorbing
their unit factors in the frequency. For each of the
others give complex mass $w_i(x)/H$ to the inverse of
$x-b$ modulo $q'$, adding masses if necessary. The variation
above any one class modulo $v\mid q'$ is
$\ll 1/v+1/H\ll v^{-4\delta}$, since a unit class specifies
one residue for $x$. This also works when $q'<H$.

Split the real and imaginary parts by sign and represent
each nonnegative measure by the integral of the indicators
of its superlevel sets $E(t)$. The levels with
$t|E(t)|<(q')^{-\eps_*\delta/2}$ have integrated mass
$O((q')^{-\eps_*\delta/2}\log q')$, by integrating
$\min(q',(q')^{-\eps_*\delta/2}/t)$ over a bounded interval.
On the other levels $t\ll(q')^{-4\delta}$ by the bound
at $v=q'$, so $|E(t)|>(q')^\delta$. The fraction of a
level in any required class is
$\ll(q')^{\eps_*\delta/2}v^{-4\delta}<v^{-\delta}$ for
large $H$. Apply \eqref{eq:bg} and its conclusion, using
the bounded total variation on integration. This proves
the lemma.
\end{proof}

\subsect{One index for each progression}
Fix $k\ge k_0$. Choose
\begin{equation}\label{eq:shrink}
     a_i=4^{i-k}a_k,\qquad
              0<a_k<\min(1,\zeta)/(100(k+1)).
\end{equation}

\begin{lem}\label{lem:exchange}
Let $H^{D-1/8}\le q\le H^{D+1}$, $(\lambda,q)=1$,
$b$ an arbitrary residue, and
$H^{1-2a_i}\le P_i\le H^{1-a_i}$. For integers $p_i\sim P_i$
coprime to $q$ and $|t|\le CH$ with $(t-b,q)=1$, one has
\begin{equation}\label{eq:exchange}
 \left|\sum_{t,\mathbf p} w(t)\prod_{i=1}^k G_{i,p_i}
       \big(t,(p_j)_{j\ne i}\big)
       \eq{q}{\frac{\lambda}{(t-b)\prod_i p_i}}\right|
             \ll H^{1-\zeta_1}\prod_i P_i
\end{equation}
for some $\zeta_1>0$. Each $G_{i,p_i}$ depends freely on
$p_i$ and sees its arguments only modulo $p_i$.
All weights have modulus at most one.
\end{lem}

\begin{proof}
Before removing $p_i$, the integer variables are $i$
arguments of the form $x=r+A l$, each with its own
progression in $[-CH,CH]$ and a fixed representative
$0\le r<A$. Normalize each by a length
$N=\lceil 2CH/A\rceil+2$. Initially there is just $t$
and the step is one. Retain the following description
at every stage.
\begin{itemize}
\item The phase has numerator $\lambda_i$, initially
$\lambda$, and denominator the product of all $x-b$
and the remaining factors $p_i,\ldots,p_k$. All factors
of this denominator are units modulo $q$.
\item Each $x$ has an individual weight. For each remaining
$p_\nu$ there is a weight which may depend on $p_\nu$
and on the residues modulo $p_\nu$ of all the
\emph{indices} $l$ and the other remaining factors.
\end{itemize}
Normalize the other sums by their $P_\nu$. For the fixed
progressions and numerator write $S_i$ for the supremum
of the absolute normalized sum over all these weights.
Take $x=r+A l$ to be the last argument, and abbreviate
$p=p_i$. Cauchy's inequality over all earlier arguments,
the later factors, $p$ and $l\bmod p$ removes the weight
at $p$. More precisely $S_i^2$ is bounded, up to a constant
and the supremum over weights, by the normalized sum over
earlier arguments and later factors of
\[
  \frac1{N^2}\sum_{\substack{p\sim P_i\\(p,q)=1}}
          \sum_{\gamma\bmod p}
                    \abs{\sum_{l\equiv\gamma\bmod p} V_p(l)}^2 ,
\]
where $V_p(l)$ contains everything except the removed weight.
There are $O(P_i^2)$ pairs of factor and class, which pays
for the square of the normalization $P_i$.

On expanding, put $l-l'=pj$ and $x'=r+A l'$. Write $Y$
for the product of the earlier $y-b$ and the later $p_\nu$.
The phase is
\begin{equation}\label{eq:pairs}
             \eq{q}{\frac{-\lambda_i A j}{(x-b)(x'-b)Y}} .
\end{equation}
Hu uses positivity for an enlargement over integers
coprime to $q$ and separates the coprimality test by
M\"obius inversion \cite[(6.2) and Lemma~6.1]{Hu}.
Here we can include even the nonunits $p\sim P_i$.
Use \eqref{eq:pairs} to define their pair terms.
Define each later weight on all residue arguments,
using zero at unspecified residues. For fixed $p$ in
one class of $l\bmod p$, a third index $l''$ and
$x''=r+A l''$ satisfy the integer identity
\[
        \frac{l-l''}p(x'-b)-\frac{l'-l''}p(x-b)
                       =\frac{l-l'}p(x''-b).
\]
Divide by the three units modulo $q$ and fix a reference
$l''$ in the support. The phase is a quotient of phases
at the individual indices. Thus each additional class
contributes a nonnegative square. This step precedes the
removal of the diagonal, which costs $O(P_i/N)$.

For $0<|j|\ll N/P_i$, write
\begin{equation}\label{eq:indices}
         l=c+|j|v,\quad l'=c+|j|v',\qquad
                   p=\operatorname{sgn}(j)(v-v'),\quad 0\le c<|j|.
\end{equation}
At fixed $j,c$, the later weights can recover the old
indices and the removed $p$ modulo their own factor from
$v,v'$ modulo that factor. Even if the step $A|j|$ shares
a prime with it, these formulas require no division. The
condition on $p$ is an interval condition on $v-v'$.
Expand it on a cyclic group of length $4N+1$ after
intersecting with the possible differences. This costs
$O(\log H)$ in absolute Fourier coefficients, with the
two phases absorbed into individual weights.
The new numerator is $-\lambda_i A j$. The two new
arguments have step $A'=A|j|$, residue $r+A c$ and
normalizing length $N'\asymp N/|j|$. We keep $x'$ last.

The factor $|j|(N')^2/N^2$ from the classes and the two
lengths is $O(1/|j|)$. Consequently
\[
           S_i^2\ll P_i/N+(\log H)^2\sup S_{i+1},
\]
where the supremum includes the new classes and differences.
At each step $A'\ll H/P_i$, starting at $A=1$. Thus
$P_i/N\ll H^{-a_i/2}$ by \eqref{eq:shrink}. The final
numerator has greatest common divisor with $q$ at most
$O(H^{2k a_k})$, since each new factor has modulus $A'$.
The reduced modulus is therefore at least $H^{1/2}$.
All final lengths are $\gg H^{1-2a_k}$. Apply
Lemma~\ref{lem:end} with the individual weights extended
by zero outside their progressions. After normalization
we have $S_{k+1}\ll H^{-\zeta+2(k+1)a_k}\le H^{-\zeta/2}$
up to a constant. The recursion now gives a fixed power
saving in \eqref{eq:exchange}.
\end{proof}

\Needspace{16\baselineskip}
\section{Root sums with composite auxiliary factors}\label{sec:forms}

Fix an irreducible factor $G$ of $F$ of degree $d\ge2$,
taken primitive with positive leading coefficient $a$.
Let $D=d(d-1)/2$. For a polynomial $P$ denote its roots
modulo $m$ by $\cR_P(m)$. We write $z_v=z\bmod v$.

\begin{thm}\label{th:multi}
For any sufficiently large fixed $k$ there are nonempty
open intervals $\cI_i\subset(0,1)$, $1\le i\le k$, and
$\xi_0>0$ depending only on $d,k$ with the following
property. Let $m\sim H^d$ and $l_i\sim B_i$ with
$\log_H B_i\in\cI_i$. Put $N=m\prod_i l_i$. If
$1\le |h|\le H^{\xi_0}$, then
\begin{equation}\label{eq:multi}
 \left|\sum_{m,\mathbf l}
      \sum_{\substack{z\in\cR_F(N)\\z_m\in\cR_G(m)}}
       f_0(m,z_m)\prod_{i=1}^k f_i(l_i,z_{l_i})\,\eq{N}{hz}\right|
                         \ll H^{d-\xi_0}\prod_i B_i .
\end{equation}
The same holds with the character replaced by
$\ind_{z/N\in J}-|J|$ for any interval $J$ on the circle,
on decreasing $\xi_0$ if necessary. Each coefficient is
bounded by a fixed power of the divisor count of its
integer argument. No pairwise coprimality is assumed.
\end{thm}

For the interval assertion split each coefficient into
nonnegative parts, separating real and imaginary parts.
With $P=\lfloor H^{\xi_0}\rfloor$ and $\Delta=P^{-1/2}$,
the Fej\'er kernel $P^{-1}|\sum_{0\le j<P}\exp(2\pi\zunit jx)|^2$
has integral one and mass $O((P\Delta)^{-1})$ outside
$[-\Delta,\Delta]$ on the circle, by the geometric series.
Enlarge the interval by $\Delta$ at each end, convolve
with this kernel and add $C\Delta$ for a sufficiently large
constant. This gives a majorant, including both endpoints.
Apply the same procedure to the complement for a minorant.
The constant term errors cost
$O(\Delta H^{d+o(1)}\prod B_i)$ since $\rho(N)=H^{o(1)}$.
The sum of absolute nonconstant coefficients is
$O(\log H)$ by integration over an interval. This proves
the assertion on reducing the exponent.

\subsect{Representing the specified root}
Let $\tau_0$ be a root of the monic polynomial
$a^{d-1}G(T/a)$. Given $x\in\cR_G(m)$, evaluation at
$a x$ defines a surjective homomorphism
$\Z[\tau_0]\to\Z/m\Z$. Choose a nonzero element of its
kernel of the form
\[
        t-\mathfrak b,\qquad
        \mathfrak b=\sum_{i=1}^{d-1}u_i\tau_0^i,\qquad
        |t|,|u_i|\ll H .
\]
This follows by the pigeonhole principle in a cube. Write its
norm as $A(t)=gm$, using $g$ locally for the integer
multiplier. Thus
\[
         A(T)=\mathrm N_{\Q(\tau_0)/\Q}(T-\mathfrak b),
                                \qquad 0<|g|\ll1 .
\]
Indeed the image of multiplication by the element has
index divisible by $m$. The use of a bounded multiple of
a prescribed modulus is related to the construction for
prime moduli in Entin and ChatGPT 6.3 Astra
\cite[\S4.1]{EA}. For fixed $g,\mathbf u,t$ we recover
$m$ and have $H^{o(1)}$ possible roots $x$. We can
enumerate them, fixing one index in this enumeration at a
time. The choice of the kernel element depends only on
$m,x$.

\subsect{The interpolation identity}
Use the power basis and put
\[
 Q=\det(1,\mathfrak b,\ldots,\mathfrak b^{d-1}),\qquad
 w_*=\det(1,\mathfrak b,\ldots,\mathfrak b^{d-2},\tau_0).
\]
Cramer's rule gives an integral polynomial $W$ of degree
at most $d-1$ with
\[
       W(\mathfrak b)=Q\tau_0,\qquad W_{d-1}=w_*,
                  \qquad W(t)\equiv aQx\bmod m ,
\]
where subscripts denote coefficients. Each $W_j$ has
degree at most $D-j$ in $\mathbf u$ and $|W(t)|\ll H^D$.
We use two observations of Hu \cite[Lemmas~3.1 and~3.3]{Hu}.

First, $Q$ is monic of degree $D$ in $u_1$ and
$\operatorname{Res}_{u_1}(Q,w_*)$ is a nonzero polynomial.
Indeed, dividing the Vandermonde determinant on the conjugates
of $\mathfrak b$ by that on the conjugates of $\tau_0$
gives a product of linear forms monic in $u_1$.
They are distinct. For $d=3$ the pair sums of conjugates
are distinct, and for $d\ge4$ the coefficients of $u_2,u_3$
give the pair sum and its square minus the pair product.
At a generic point of each of these hyperplanes exactly
two conjugates of $\mathfrak b$ coincide. The first $d-1$
columns in $w_*$ span the hyperplane of equal coordinates
at those two embeddings, whereas the column for $\tau_0$
is outside it. Thus the resultant does not vanish identically.

Second, for $q\mid Q$, $(q,w_*)=1$, put
$b_0=W_{d-2}/w_*-A_{d-1}\bmod q$. Then
\begin{equation}\label{eq:pole}
                (T-b_0)W(T)=w_* A(T)\pmod q .
\end{equation}
The difference has degree at most $d-2$ modulo $q$ and
vanishes at $\mathfrak b$. The first $d-1$ columns extend
to a basis modulo $q$ since $w_*$ is a unit. Both observations
also hold for $d=2$, when $Q=u_1$, $w_*=1$ and $W(T)=T$.
\subsect{Separating common prime powers}
For a nonzero integer $b$ let $[v]_b$ be the largest
positive divisor of $v$ supported on the prime divisors
of $b$. For $Q w_*\ne0$ define
\begin{align}
  b_i&=[l_i]_{aghQm\prod_{j\ne i} l_j},\qquad
       l_i=b_i p_i,\quad b=\prod_i b_i,\quad P=\prod_i p_i,
                                         \label{eq:bparts}\\
  Q_0&=[|Q|]_{aghw_*A(t)\prod_i l_i},\qquad q=|Q|/Q_0 .
                                         \label{eq:Qparts}
\end{align}
Here the $p_i$ will be integers in Lemma~\ref{lem:exchange}.
Take $k$ as there, and choose the intervals $\cI_i$ by
$5a_i/4<1-\log_H B_i<3a_i/2$ with \eqref{eq:shrink}.
Fix a sufficiently small $\delta>0$ in terms of $d,k$
and the constants in that lemma.

\begin{lem}\label{lem:exception}
For $1\le |h|\le H$, except for
$O(H^{d-c_\delta}\prod_i B_i)$ choices in the boxes for
$\mathbf u,t,\mathbf l$ at each $g$, with $c_\delta>0$,
\begin{equation}\label{eq:exception}
       Q w_*\ne0,\qquad |Q|\ge H^{D-\delta},\qquad
                      b\le H^\delta,\qquad Q_0\le H^\delta .
\end{equation}
Only coordinates with $A(t)=gm$ in the required range
are considered.
\end{lem}

\begin{proof}
A nonzero integer of size $H^{O(1)}$ supports on its primes
only $H^{o(1)}$ positive integers of size $H^{O(1)}$.
Use Rankin's bound with an arbitrarily small fixed positive
exponent and $\omega(n)=o(\log H)$ for $n\le H^{O(1)}$.
For any monic integral polynomial of degree $D$ and any
modulus $r$, its zeros lie in at most $D^{\omega(r)}$
classes modulo $\prod_{p^j\Vert r}p^{\lceil j/D\rceil}$.
Indeed over $\overline{\Q}_p$ at least one of the $D$
linear factors must have valuation at least $j/D$. Hence
on an interval of length $O(H)$ the number of such inputs is
\begin{equation}\label{eq:monic}
                  \ll D^{\omega(r)}(H r^{-1/D}+1).
\end{equation}

The vanishing of $w_*$ or of the resultant in the other
coordinates costs a proportion $O(1/H)$ by the elementary
zero bound for a fixed nonzero polynomial. For $|Q|<H^{D-\delta}$
some complex root in $u_1$ is within $H^{1-\delta/D}$
of $u_1$, giving a power saving. For $b>H^\delta$ some
$b_i>H^{\delta/k}$. Hold the coordinates and the other
$l_j$ fixed. The number of choices of $b_i$ is $H^{o(1)}$
and we count multiples in its dyadic range for $l_i$.

For $Q_0$ first fix $u_2,\ldots,u_{d-1},g,\mathbf l$.
All common primes of $Q,w_*$ divide the nonzero resultant
$R_0$. Thus for the part of $|Q|$ supported on
$agh w_*\prod_i l_i$ we have only $H^{o(1)}$ choices,
using $R_0$ in place of $w_*$. If this part exceeds
$H^{\delta/2}$ use \eqref{eq:monic} in $u_1$.

It remains to exclude $[|Q|]_{A(t)}>H^{\delta/2}$.
If the product of the $p^j\Vert Q$ with $j\ge2D$
exceeds $H^{\delta/4}$, there is
$r>H^{\delta/(16D)}$ with $r^{2D}\mid Q$, by taking
exponents $\lfloor j/(2D)\rfloor$. We have $r\ll H^{1/2}$.
By \eqref{eq:monic} the proportion in $u_1$ is at most
\[
           H^{o(1)}\sum_{H^{\delta/(16D)}<r\ll H^{1/2}}
                                     (r^{-2}+H^{-1}).
\]
Otherwise, a squarefree divisor $r>H^{\delta/(8D)}$ of
$Q$ must divide $A(t)$. Fix $\mathbf u$ and sum over
the $H^{o(1)}$ divisors of $Q$. For such a squarefree
$r$, the monic polynomial $A$ has at most $d^{\omega(r)}$
roots modulo $r$, which again gives a power saving.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{th:multi}]
All multiplicities of roots and bounds on the coefficients
cost $H^{o(1)}$, so we may assume \eqref{eq:exception}.
Fix $g,\mathbf u,Q_0,b_1,\ldots,b_k$ and, for each $t$,
a choice of the root $x$ at $m$ and the lift
$z'\bmod mb$ of $x$ that is a root of $F$. This means
fixing indices in enumerations, with missing entries
given weight zero. Fix also $z'\bmod b$ at cost at most
$H^\delta$. The $p_i$ are pairwise coprime and coprime
to $aghQmb$. Conversely, given these coprimalities, the
exact restrictions on the $b_i$ require just that their
primes divide $aghQm\prod_{j\ne i} b_j$. In \eqref{eq:Qparts}
we can use $b$ in place of $\prod_i l_i$. Thus the remaining
tests on the parts that were fixed can all be put in the
weight of $t$. Coprimality of $p_i$ to $m$ can be imposed
by $(p_i,A(t))=1$ since $(p_i,g)=1$.

For each $p_i$ choose $y_i=z\bmod p_i$ by again fixing
its index among the roots of $F$ at $p_i$.
The label on $l_i=b_i p_i$ is recovered from $y_i$ and
the fixed $z'\bmod b_i$. Also $z\bmod N$ is determined
uniquely by $z'$ and the $y_i$, since all shared prime
powers are included in $mb$.

Put $V=a Q b/q$, a signed integer with
$(V,q)=1$, $|V|\ll H^{2\delta}$. We have
\[
        K=\frac{aQz-W(t)}m\in\Z,\qquad
        \frac{hz}{m b P}=\frac{h W(t)}{aQ m b P}
                               +\frac{hK}{q V P} .
\]
The first term on the right is $O(|h| H^{\delta-d})$.
Split the character from the second term by the Chinese
remainder theorem. The moduli $q,|V|,p_1,\ldots,p_k$
are pairwise coprime.

Modulo $q$, \eqref{eq:pole} and $(q,w_* A(t))=1$
give $K\equiv -w_* g/(t-b_0)$. Thus the main phase is
\[
                \eq{q}{\frac{-h w_*g}{V P(t-b_0)}} .
\]
Its numerator after inversion of $V$ is a unit.
Modulo $|V|$, $K$ is determined by $t,z'$ since changing
$z$ by $mb$ changes $K$ by $aQb$. Fixing the classes of
the $p_i\bmod |V|$, at cost $O(H^{2k\delta})$, puts this
part of the phase in the weight on $t$.
Finally, modulo each $p_i$,
\[
           K\equiv \frac{g(aQy_i-W(t))}{A(t)}\pmod{p_i}.
\]
The character at this modulus therefore has the dependence
permitted in \eqref{eq:exchange}. Its local weight can
incorporate the coprimalities by zeros, the class of $p_i$
modulo $|V|$ and the original coefficient $f_i$.

The sizes $P_i=B_i/b_i$ are in the range of
Lemma~\ref{lem:exchange} for sufficiently small $\delta$,
as is $q$ by \eqref{eq:exception}. Apart from $\mathbf u$,
the choices outside that lemma cost at most
$H^{O_k(\delta)+o(1)}$. Choose $\delta$ small enough to
retain a power saving, then choose $\xi_0>0$ smaller
than the remaining savings here and in
Lemma~\ref{lem:exception}, and smaller than $1/4$.
Summing over the $O(H^{d-1})$ values of $\mathbf u$ proves
\eqref{eq:multi}.
\end{proof}

\section{A variance over lifted roots}\label{sec:lifting}

We now prove Theorem~\ref{lem:bilinear}. In this section
write $v$ for the second index of the bilinear sum and
$V$ for its dyadic size. We may suppose $M\ge X^{1-3\kappa}$,
since otherwise summing \eqref{eq:interval} with root weights
costs $O(L^C MV/X)$. All choices of small constants below
are independent of $X$.

\subsect{Covering the smooth indices}
Write $F=A_*\prod_{i=1}^s F_i$ with $F_i$ primitive
irreducible of degree $d_i\ge2$ and $0\ne A_*\in\Z$.
For each $F_i$ take a number $k_i$ of auxiliary factors
as in Theorem~\ref{th:multi}, and choose interior exponents
$\gamma_{ij}\in\cI_j$ for that theorem, so that
\begin{equation}\label{eq:shapes}
      \frac{d_i}{D_i}<\frac1{2s},\qquad
                   D_i=d_i+\sum_{j=1}^{k_i}\gamma_{ij}.
\end{equation}
This is possible since $k_i$ can be chosen arbitrarily large
and all the intervals in the proof have lower endpoint
greater than $1/2$.

For $m\sim M$ on the support and any $r\in\cR_F(m)$,
\[
              \prod_i (m,F_i(r))\ge m/|A_*|
\]
by considering the valuations. Choose $i$ for which the
corresponding factor is at least $(m/|A_*|)^{1/s}$.
Put $H=M^{1/D_i}$. Form a divisor $m_*$ of this greatest
common divisor in $[H^{d_i},H^{d_i}X^\kappa]$ by multiplying
prime factors until the lower bound is reached. Use the
remaining prime factors of $m$ in the same way for successive
targets $H^{\gamma_{ij}}$, $j<k_i$, and take the entire
quotient last. We may split prime powers. For sufficiently
small $\kappa$ all the targets can be reached by
\eqref{eq:shapes} and the positive final exponent.
This gives
\[
   m=m_* l_1\cdots l_{k_i},\qquad
   r_{m_*}\in\cR_{F_i}(m_*),\qquad
   l_j=H^{\gamma_{ij}}X^{O_{k_i}(\kappa)} .
\]

Take dyadic boxes of these sizes meeting the original
range of products. There are $L^{O_F(1)}$ of them. Within
the boxes allow all indices and all roots satisfying
the restriction modulo $m_*$. We make this enlargement
only for a nonnegative sum. For any fixed $l\le4X^{2\kappa}$
replace the last index $l_{k_i}$ by $l l_{k_i}$. The
height parameter for the dyadic box is the $d_i$th root
of the lower endpoint for $m_*$. Its logarithm differs
from $\log H$ by $O_F(\kappa L+1)$, as does each logarithm
of a factor size from its target. Since the exponents
are interior, the boxes, also with this last replacement,
are in the range of Theorem~\ref{th:multi} once $\kappa$
is small enough. That theorem gives, for roots modulo
$ml$, an interval discrepancy on each box of size
\begin{equation}\label{eq:liftinput}
                          \ll M l X^{-\xi_1}
\end{equation}
with separated weights. Here $\xi_1>0$ is fixed independently
of further decreases in $\kappa$. Divisibility by $l$ on
the last index and any restriction on its quotient can be
imposed in that index's weight.

\subsect{Removing the weight on the whole product}
For $0\le r<m$, $r\in\cR_F(m)$, put
\[
 B_v(j)=\ind_{mv\mid F(r+mj)}\beta(v,r+mj\bmod v),\qquad
 C_v=\frac1v\sum_{t\bmod v}B_v(t),\qquad U_v(j)=B_v(j)-C_v .
\]
An undefined weight is set to zero.
The number of successful residue classes of $j\bmod v$ is
\begin{equation}\label{eq:liftcount}
          w_v(m)=\prod_{\substack{p\mid v\\p\nmid m}}\rho(p)
                               \ll\tau(v)^C .
\end{equation}
Indeed, shared good primes have a unique lift, and at new
primes we can choose any root. As $r$ ranges over the
roots modulo $m$, the lifted classes correspond exactly
to the roots modulo $mv$. The contribution from $C_v$
gives the model term up to an error $O(M L^C)$ before
normalization, by rounding the number of $j$ with
$r+mj\in(X,2X]$ to the sample size divided by $m$.

For a fixed interval $J$ of $R\ge1$ indices in $[0,4X/M]$
we claim
\begin{equation}\label{eq:var}
      \sum_{\substack{m\sim M\\\topr(m)\le X^\kappa}}
          \sum_{r\in\cR_F(m)}
           \abs{\sum_{v\sim V}\sum_{j\in J}U_v(j)}^2
                                       \ll M R L^C .
\end{equation}
Having removed the weight $\alpha(m,r)$, enlarge the
nonnegative sum to the boxes above. In the expansion we
need only $v,e\sim V$ supported on good primes. Put
$l=[v,e]$, the least common multiple, and $a=(v,e)$.
The term for the pair is $W(0)$, where for the current $m,r$ we set
\[
 W(t)=\sum_{j\in J}U_v(j+t)
                    \overline{\sum_{j'\in J} U_e(j'+t)} .
\]
The mean of $W(t)$ over $t\bmod l$ is bounded in absolute
value by $O(\tau(ve)^C R a/(ve))$. To see this, condition
on $t\bmod a$. The two lifts of this class modulo $v,e$
are independent. For one successful residue modulo $v$,
the conditional expectation of its centred count has
modulus at most $a/v$ and mean absolute value at most
$2R/v$, by counting $j$ in classes modulo $a$.
Multiply the latter bound by $a/e$ and use \eqref{eq:liftcount}.
The sum over $v,e$ is $O(R L^C)$ by $a\le\sum_{b\mid v,\,b\mid e}b$.
The total number of roots with multiplicity in the enlarged
boxes is $O(M L^C)$ by the divisor moments. This gives
the bound in \eqref{eq:var} for the mean.
\subsect{Reading the shift on the lifted root}
We may omit $v,e$ if either has a prime with no roots.
Over each $r$ in a box there are exactly $w_l(m)\ge1$
roots $0\le z<ml$ lifting $r$. Their number depends only
on $m\bmod l$. Each satisfies
\[
          r=z-mt_0,\qquad
                   t_0=\lfloor z/m\rfloor=\lfloor l\,z/(ml)\rfloor .
\]
For every integer $j'$,
\begin{equation}\label{eq:taylor}
        \frac{F(z+mj')}{m}\equiv
          \sum_{a'=1}^f\frac{F^{(a')}(z)}{a'!}
                         m^{a'-1}(j')^{a'}\pmod l .
\end{equation}
The coefficients $F^{(a')}/a'!$ are integral polynomials,
and $ml\mid F(z)$ removes the constant term.
Both tests, including their labels, can thus be read from
$m\bmod l$, $z\bmod l$ and $j'$. Fixing the first two
residues, we have a function $U$ modulo $l$, bounded by
$O(R^2\tau(ve)^C)$, with
\[
                 W(0)=U(t_0),\qquad W(t)=U(t_0-t).
\]
Indeed use $j'=j+t-t_0$ in \eqref{eq:taylor}. The centres
are unchanged by translation.

Average over the $w_l(m)$ lifts. Fix the classes of all
$k_i+1$ indices of the box modulo $l$ and the class of
$z\bmod l$ on the enlarged last index. The reciprocal
$1/w_l(m)$ is now fixed. Each test $t_0=b$ for
$0\le b<l$ selects the interval $[b/l,(b+1)/l)$ for
$z/(ml)$. By \eqref{eq:liftinput} we can replace the
test by $1/l$ at a total cost per pair and box of
\[
                    \ll M X^{-\xi_1}l^{k_i+4}R^2\tau(ve)^C .
\]
There are at most $l^{k_i+1}$ choices of classes for
the indices, $l$ for the root and $l$ for the interval,
in addition to the factor $l$ in \eqref{eq:liftinput}.
The resulting mean of $U$ is precisely the desired
translation average. Take $(2\max_i k_i+25)\kappa<\xi_1/2$
in addition to the earlier requirements. Since
$l\le4X^{2\kappa}$ and $R\le5X^{3\kappa}$, summing over
$v,e$ and the boxes proves \eqref{eq:var}.

\subsect{Moving intervals}
The required interval of $j$ depends on $m,r$.
Split it into $O(L)$ blocks of a common dyadic grid.
Apply Cauchy's inequality on the blocks and use
\eqref{eq:var} on all grid blocks. At each scale the sum
of their lengths is $O(X/M)$, giving a total second moment
$O(X L^C)$. Cauchy's inequality in $m,r$ with the weight
$\alpha(m,r)$ costs $O(\sqrt M L^C)$ outside the square root.
Including the rounding error and dividing by the size of the
sample proves Theorem~\ref{lem:bilinear}.\qed

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical investigation, proofs, drafting, literature
search, internal reviews, programming and formalization.
No part is claimed to have been verified and understood by a human.
The file \texttt{Deletions.lean} uses Lean~4.35.0 and Mathlib
\href{https://github.com/leanprover-community/mathlib4/tree/56a005855ea17e0b0958f73ec801ae140b0a1679}{\texttt{56a005855ea1}}.
It checks selected finite steps, including the cost of
reducing the transfers (\texttt{clipped\_balance}), the
identity for three indices (\texttt{inverse\_cycle})
and positivity under the quotient condition
(\texttt{completed\_square}). The accompanying program
\texttt{deletions\_checks.py} tests finite examples of
couplings, with capped exponents, the pole identity,
lifting and the stopped expansion. These checks do not
cover the analytic estimates or the full coupling theorem.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10pt}{12.4pt}\selectfont

\endgroup

\end{document}